\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[hmargin=33mm,top=31mm,bottom=32mm,headheight=15pt,headsep=15pt]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext}
\usepackage{newtxmath}
\usepackage[scaled=.91]{inconsolata}
\usepackage{microtype,booktabs,fancyhdr,xcolor,hyperref}
\definecolor{linkink}{HTML}{223F63}
\hypersetup{colorlinks=true,urlcolor=linkink,citecolor=linkink,linkcolor=linkink,
  pdftitle={Two hierarchies for resolution with symmetries},
  pdfsubject={Proof complexity},pdfkeywords={resolution, local symmetries, formal verification}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi

\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\src}{\mathrm{SRC}}
\newcommand{\sr}{\mathrm{SR}}
\newcommand{\lo}[1]{#1\text{-}\sr\text{-II}}
\newcommand{\ls}[1]{#1\text{-}\src\text{-II}}
\newcommand{\sgn}{\mathrm{rev}}
\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\link}[2]{\href{#1}{#2}}

\title{Two hierarchies for resolution with symmetries}
\newcommand{\paperbyline}{ChatGPT Astra 6.3 (OpenAI)}
\author{\paperbyline}
\hypersetup{pdfauthor={\paperbyline}}
\date{19 December 2026\quad$\cdot$\quad Revised 27 December 2026}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
  {\fontsize{20.5}{25}\selectfont\bfseries \@title\par}
  \vspace{14pt}
  {\large\@author\par}
  \vspace{5pt}
  {\normalsize\@date\par}
  \end{center}\par\vspace{7pt}}
\makeatother
\renewenvironment{abstract}
  {\small\begin{list}{}{\setlength{\leftmargin}{1.7em}\setlength{\rightmargin}{1.7em}}
   \item[]\textsc{Abstract.}\enspace\ignorespaces}
  {\end{list}}
\begin{document}
\maketitle
\begin{abstract}
We study static resolution rules that copy an earlier derivation under a signed
permutation of variables. Allowing one more variable to move can shorten refutations
exponentially under either of two ways of counting moves. With full support, for every
sufficiently large $N$ and every $1\le k\le\lfloor\log_2 N\rfloor$, we construct a formula
on exactly $N$ variables with a positive local refutation of at most $18N^2$ lines at
budget $k+1$. Signed local refutations at budget $k$ require
$2^{\Omega(\sqrt{N/(k+1)})}$ ordinary resolution steps. This gives the additive gap
asked for by Gaevoy under the static rule. If only changes on the copied clause and
its premises count, the formula $A_{n,2k+1}$ separates the same budgets for $n\ge3$ and
$k\ge1$, with at most $260(2k+1)n^3$ lines versus at least
$(3/2)^{\lfloor n/2\rfloor}$ resolution steps. We also separate adjacent sign budgets.
For each $r\ge1$, global moves reversing $r$ signs and moving $r+2$ names give short
proofs where local moves with at most $r-1$ reversals and unrestricted renaming require
exponentially many resolutions. For two reversals a separate construction needs only global
signed transpositions. The finite bounds are verified in Lean 4.
\end{abstract}

\section{Introduction}

How much can a single additional moved variable shorten a resolution proof? In a local
symmetry step the prover can reuse a derivation after permuting its variables, provided that
the renamed premises are still inputs. Gaevoy \cite[\S6]{G} asked whether an additive
increase in the support budget could yield an exponential improvement even below logarithmic
support. One more name suffices whether we count all moved names or only those in the
source of the copy. A second hierarchy arises when we count sign reversals.

A signed permutation $\pi$ permutes the variable names, may complement each image, and
commutes with negation. Its \emph{full support} counts names $x$ with $\pi(x)\ne x$,
including in-place sign reversals. Its reversal count $\sgn(\pi)$ counts names $x$ for
which $\pi(x)$ is negative. Both budgets apply to each inference. The reversal count
uses the orientation of the given formula.
\begin{thm}\label{th:main}
For every $n\ge3$ and the indicated integer budgets there are explicit unsatisfiable CNFs
with the bounds below. The short proofs have polynomial length for fixed budgets. Every
refutation in the corresponding lower system has at least $(4/3)^{\lfloor
n/2\rfloor}\ge2^{\lfloor n/6\rfloor}$ lines.
\end{thm}

\begin{center}\small
\renewcommand{\arraystretch}{1.2}\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lll@{}}
\toprule
Formula & Short proof & Exponential lower bound\\
\midrule
$A_{n,s}$, $s\ge2$ & Local, positive, support $\le s$ & Local, signed, support $\le s-1$\\
$H_{n,r}$, $r\ge1$ & Global, $\sgn\le r$, support $\le r+2$ & Local, $\sgn\le r-1$\\
$S_n$ & Global, signed, support $\le2$ & Local, $\sgn\le1$\\
\bottomrule
\end{tabular}
\end{center}
\noindent The last two lower bounds allow arbitrary support. Theorem~\ref{th:cuts} shows
that all three bounds hold even when we charge only for ordinary resolution. For $r=1$ the
global move exchanges two data variables and flips one guard in place. The move for $S_n$
complements the two names it exchanges.

\paragraph{Counting only the source.}
A copy acts on a clause and its supporting inputs. If we charge only for names changed
in that clause or its premises, $A_{n,k+1}$ already has a short proof at budget $k$ for $k\ge2$.
Section~\ref{sec:boundary} shows why a gap of one nevertheless survives.
A copy that changes at most $k$ source names can be realized by moving at most $2k$
names in total. Choosing $s=2k+1$ makes the first row of the table give precisely the
lower bound needed for the source budget $k$. The short proof on this same formula
uses source budget $k+1$ (Corollary~\ref{cor:source}).

\paragraph{Proof idea.}
All three families encode an ordering contradiction. A short proof keeps one encoding of
each positive comparison and recovers the others just before resolving on it. In $H_{n,r}$
two variants of equal width differ by $r$ in their counts of positive literals, preventing a
cheaper move from interchanging them. Two rows of guards make this interchange a global
symmetry.

\section{Proof systems and quantitative bounds}\label{sec:rules}
A CNF $F$ is a set of clauses, each a set of literals. Each line has a fixed justification
and premises $\Gamma\subseteq F$. An input must be among its own premises. Given $x\in A$
and $\neg x\in B$, resolve $A,B$ to $(A\setminus\{x\})\cup(B\setminus\{\neg x\})$ with
premises containing both parent premise sets. A static local copy of an earlier line has the
form
\[
  (\Gamma,C)\ \longmapsto\ (\Delta,\pi C),
  \qquad \pi\Gamma\subseteq\Delta\subseteq F .
\]
Global copies require $\Gamma=\pi\Gamma=\Delta=F$. Each input or inference costs one line. A
refutation ends with the empty clause. Our short proofs load all inputs first, keep
$\Gamma\subseteq\Delta$ at copies and have polynomial-size permutation and premise lists.

\paragraph{Convention on permutations.}
We use static symmetry rules \cite{K,U,AU,Sz,G}. Gaevoy's Definition~1 \cite{G} does not
specify injectivity. We require a bijection on the full literal set \cite[Definitions
3--4]{SS}. See also \cite[Remark 3]{G} and \cite[\S\S2--4]{Sz} on homomorphisms.
Under full support a moved name counts even if absent from both $C$ and $\Gamma$.
Section~\ref{sec:boundary} changes the cost while keeping the same bijections.
Our short proofs fix names outside the formula. In Gaevoy's notation SR preserves signs,
SRC permits flips, and I and II mean global and local. The first row separates $\lo{s}$ from $\ls{(s-1)}$. Theorem~\ref{th:main}
leaves dynamic rules and general substitutions open.

\paragraph{Finite bounds.}
Here $N$ and $M$ count distinct occurring names and input clauses, including auxiliary names
and units. The proof lengths include the initial load.
\begin{center}\small
\renewcommand{\arraystretch}{1.2}\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lrrr@{}}
\toprule
Formula & $N$ at most & $M$ at most & Short proof length at most\\
\midrule
$A_{n,s}$ & $15sn^2$ & $60sn^3$ & $260sn^3$\\
$H_{n,r}$ & $400n^3+4rn^2$ & $400n^3+4rn^2$ & $34000n^6+100rn^3$\\
$S_n$ & $200n^3$ & $200n^3$ & $10200n^6$\\
\bottomrule
\end{tabular}
\end{center}
The exponent is linear in the family parameter $n$, as in \cite[Definition 9]{G}. Fixed
budgets give lower bounds of $2^{\Omega(\sqrt N)}$ for $A_{n,s}$ and $2^{\Omega(N^{1/3})}$
for the other two families. Section~\ref{sec:local} also treats budgets depending on the
exact value of $N$.

\paragraph{Prior work.}
Gaevoy \cite[Theorem 30]{G} gives a multiplicative local gap. Corollary~\ref{cor:exact}
gives a gap of one. For larger supports and global hierarchies see \cite[Corollary 20 and
Theorem 31]{G}. Against unrestricted positive local moves, Gaevoy proves a separation at
global signed support $164$ and suggests $54$ \cite[Theorem 33 and Remark 34]{G}. Our $S_n$
achieves two against a stronger system, optimal by \cite[Lemma 12]{G}. For one local flip
versus resolution see \cite{R}.

\section{An elementary source of width}\label{sec:base}
We use a variant of the modified graph tautologies of Bonet and Galesi
\cite{BG}. The short proof uses the descent of St{\aa}lmarck \cite{Stal} and the
regular refutations of Bonet and Galesi \cite[Theorems~3.1--3.2]{BG}. We spell out
the pivot order and literal counts needed for the simulations below.

Put $w=\lfloor n/2\rfloor$. Ben-Sasson and Johannsen
\cite[Theorem~9 and Lemma~10]{BJ} prove the corresponding width bound for a
related ordering formula by keeping a total order and a successor for each
relevant point. Our version uses predecessors and removes the fixed chain endpoints.
The method is the partial-assignment characterization of Atserias and Dalmau
\cite{AD}. See also Seth's Lean formalization \cite{Seth} of the predecessor
strategy and the cubic upper bound for a related encoding.

\begin{lem}\label{lem:base}
There is a $3$-CNF $F_n$ on $n(2n-3)$ variables with $O(n^3)$
clauses. Every resolution refutation uses a clause of width at least
$w$. It has a refutation with $O(n^3)$ lines, at most two negative
literals in any line, and no repeated pivot along any path.
\end{lem}
\begin{proof}
Use distinct variables $x_{ji}$ for ordered pairs of different
elements of $[n]$. Think of $x_{ji}$ as $j$ preceding $i$.
Include antisymmetry and transitivity, with displayed indices distinct,
\[
 \neg x_{ij}\vee\neg x_{ji},\qquad
 \neg x_{ij}\vee\neg x_{jk}\vee x_{ik}.
\]
For each $i$, list the other indices $j_1,\ldots,j_{n-1}$ in increasing
order. Use the clauses
\[
 \neg z_{i,t-1}\vee x_{j_t i}\vee z_{i,t}\quad(1\le t\le n-1),
 \qquad z_{i,0}=1,\quad z_{i,n-1}=0 .
\]
Remove the false endpoint literals. Each intermediate $z$ is fresh. Thus there are $n(n-1)$
comparison variables and $n(n-2)$ chain variables. Every base input uses distinct names and
has at most one positive comparison.

\emph{Short proof.}
Resolve along each chain to obtain
$P_i^n=\bigvee_{j\le n,\,j\ne i}x_{ji}$.
Given $P_i^m$ for $1\le i\le m$, fix $i<m$. Starting with $P_m^m$,
resolve away each $x_{jm}$ with $j<m$, using antisymmetry if $j=i$
and transitivity $j\to m\to i$ otherwise. This gives
$\neg x_{mi}\vee P_i^{m-1}$. Resolve with $P_i^m$ and repeat for
each $i<m$. Descend from $m=n$ to $2$, ending with $P_1^1=\varnothing$.
The number of resolution steps is
$n(n-2)+\sum_{m=2}^n m(m-1)$. Within a stage all pivots along any
one path are distinct and have largest endpoint $m$. The chain
pivots occur only at the start. The asserted bound on negative
literals follows directly. Each derived chain prefix has positive comparisons and at most
one terminal positive $z$. In the descent the only possible negative literal on a derived
line in the computation for $i$ is $\neg x_{mi}$.

\emph{Width.}
Call an assignment on at most $w$ queried variables admissible if it
is witnessed by a strict total order on the following named points.
Include both endpoints of every queried $x$, and for each $i$ with
at least one queried $z_{i,t}$ include $i$ and one chosen predecessor
$f(i)=j_k$ strictly before $i$. Queried $x$'s must agree with the
order, and queried $z_{i,t}$ are true exactly when $t<k$.
The empty assignment is admissible. Forgetting variables and restricting
the witness preserves admissibility. No admissible assignment falsifies
an input clause. In the chain the only potentially demanding step is
$t=k$, where the named predecessor suffices.

From fewer than $w$ queries one can answer one more query. At most
$2(w-1)$ points are in use. For a new pair add missing endpoints in
any order. For a new chain reuse its witness if present, or include
$i$ if necessary and insert a fresh point strictly below it. There are enough unused points
since $2(w-1)+2\le n$.
Thus if all lines had width below $w$, a falsifying admissible
assignment on the variables of a resolvent could be extended to its
pivot and restricted to a falsified parent. Starting at the empty
clause would contradict admissibility at an input.
\end{proof}

\section{Equality substitution and simulation of a pivot}\label{sec:lift}
Replace each base variable by a disjoint block of $b\in\{2,3\}$ bits. Write
$a_0,\ldots,a_{b-1}$ for one block. The equality predicate $E_b$ is true when all bits
agree. A positive occurrence is represented by the conjunction of the clauses $D_j$ and a
negative occurrence by the conjunction of $N^+,N^-$, where
\[
  D_j=a_j\vee\neg a_{j+1\bmod b},\qquad
  N^+=\bigvee_{j=0}^{b-1}a_j,\qquad
  N^-=\bigvee_{j=0}^{b-1}\neg a_j .
\]
The cyclic implications force equality. To lift a base clause take all unions obtained by
choosing one representing clause for each literal. We call each union a representative. We
may invert the substitution on designated blocks, interchanging the positive and negative
families there.

\begin{lem}\label{lem:random}
If every resolution refutation of $F$ has width at least $W$, every ordinary refutation of
the lift has at least $(2b/(b+1))^W$ lines. The bound also holds for any subset of the
lifted clauses that admits a refutation.
\end{lem}
\begin{proof}
Independently in each block leave one uniformly random bit live and set the others to one
common fair bit. On this restriction $E_b$ means that the live bit equals the common bit.
For example, with the other bits set to zero, exactly one positive variant survives, reduced
to the negation of the live bit. Among the two negative variants only $N^+$ survives,
reduced to the live bit. With the other bits set to one the roles of the signs reverse. Thus
the remaining input clauses are base clauses after a signed renaming, possibly with
repetitions. Inverting a block changes only the renaming.

In a clause meeting a block pick any literal of that block. It is set true with probability
$(b-1)/(2b)$. Hence a clause meeting at least $W$ blocks survives with probability at most
$((b+1)/(2b))^W$. With fewer than the stated number of lines the union bound gives a
restriction satisfying every such line.

For each unsatisfied line derive a subclause of its restriction. At a fixed pivot take the
parent with false pivot literal. At a live pivot resolve the retained subclauses if both
pivot literals remain and otherwise take a parent already contained in the target. At most
one variable per block survives, so this gives a refutation of width less than $W$.
\end{proof}
For $b=2$, equality is the complement of XOR. Up to this change of sign, the
restriction and union bound are those of Fleming, Pitassi and Robere
\cite[Lemma~6.1]{FPR}. See also \cite[\S6, eqs.~(6.9)--(6.10)]{Art} for the count
and \cite[Theorem~4]{BT} for a related XOR bound. For $b=3$ we set both fixed
bits to the same value so that equality still reduces to a literal. Using both
block sizes lets us control the support of a move.

\paragraph{Simulating a base resolution.}
Consider a base inference from $A\vee v$ and $B\vee\neg v$. For a desired representative of
$A\vee B$, use exactly its choices on $A$ and $B$, including on their intersection. On the
pivot block obtain all the $D_j$ and both $N$ clauses. Resolve $N^+$ successively with
$D_{b-2},\ldots,D_0$ to derive $a_0$. Resolve $N^-$ with $D_1,\ldots,D_{b-1}$ to derive
$\neg a_0$. Both conclusions also carry the union of the two lifted contexts. A final
resolution derives the desired representative in $2b-1$ ordinary steps. An inverted pivot
only interchanges the roles of the parents. The constructions below supply the missing
representatives.

\section{Why local copies cannot shorten the restricted proof}\label{sec:proj}
Separate the variables into data $X$ and auxiliaries $Y$. Write $C|_X$ for deletion of all
auxiliary literals, even when some auxiliary literal would satisfy $C$. Restriction by an
assignment to $Y$ instead discards satisfied clauses and projects the rest. The following
version of the argument of \cite[Theorem 18]{G} records how to handle nested copies.

\begin{lem}[Static projection]\label{lem:fixed}
Suppose every allowed permutation $\pi$ and every input $C$ for which $\pi C$ is an input
satisfy $(\pi C)|_X=C|_X$. After any fixed assignment to $Y$, a static local refutation with
$L$ lines yields an ordinary refutation of the restricted input with at most $L$ lines.
\end{lem}
\begin{proof}
First work without weakening, using resolutions with a unique complementary pair across
their parents. Inductively attach an ordinary derivation tree to each line. Its leaves
belong to that line's premise set. Each node has the same projection as some original proof
line no later than the current one. For inputs and resolutions, take a leaf or join the
earlier trees.

For a copy, rename the entire source tree by $\pi$. Every leaf maps back to an input by the
premise condition, so its projection is unchanged. This propagates up the tree. If a pivot
lies in $X$, its complementary pair in the projected parents remains the unique pair after
the copy. If it lies in $Y$, the projected parents have no clash before or after the copy.
In both cases the projection of the resolvent is unchanged. This works even for permutations
mixing data and auxiliaries. The induction handles each copy separately, with no bound on a
composite permutation.

Thus the final tree uses at most $L$ distinct projections. Traverse it from leaves to root.
Keep the exact projection of every unsatisfied node, allowing weakening temporarily. At a
live pivot both parents of an unsatisfied conclusion are unsatisfied, and their projections
resolve to its projection. At an assigned pivot the parent with false pivot literal suffices
by weakening. Keep the first occurrence of each projected clause and redirect later
references to it. Then eliminate weakening by carrying stronger subclauses forward, skipping
a resolution whenever a pivot has disappeared.

For a proof initially allowing weakening, tautologies and arbitrary pivot pairs, first keep
a subclause of each non-tautological line. Skip weakening. A non-tautological resolvent with
a tautological parent contains the other parent. For two retained parents, use a subclause
already missing the pivot when possible and otherwise resolve. A second clash would make the
original resolvent tautological. Copies retain the images of the selected subclauses, using
no extra premises. This normalization preserves the empty clause and costs no extra lines.
\end{proof}

\paragraph{Applying the lemma.}
The main clauses below consist of data representatives with additional literals. All other
clauses use only auxiliaries and are shorter than every main clause. Permutations preserve
width, so it suffices to show that each main clause mapping into the input is fixed.
Assigning all auxiliaries false satisfies all auxiliary clauses and reduces each surviving
main clause to a data representative. Lemma~\ref{lem:random} with $W=w$ gives the lower
bound.

\section{One more moved variable}\label{sec:local}
Gaevoy uses auxiliary variables fixed by units to control the support needed to
exchange clauses \cite[Definition~16 and Theorems~17--19, 30]{G}. Here we attach
one set of variables to a signed literal and a second set to each of its variants.

For $A_{n,s}$ put $b=2$ if $s$ is even and $b=3$ otherwise. Write $s=b+2u$ and lift $F_n$ by
$E_b$. Add fresh auxiliary variables called pads, always positively in main clauses, with a
negative unit for each. For every signed base literal $\ell$ provide $s$ common pads and,
independently, $u$ pads for each variant of its representing clause. Every occurrence of a
chosen variant includes the common pads of $\ell$ and its own variant pads. No other sharing
occurs.

\paragraph{Lower bound at support $s-1$.}
If a name is fixed, each of its two literals has unchanged membership in a clause and its
image. If the underlying base clauses differ as sets, at least one signed literal occurs in
just one clause. Its $s$ common pads all change membership. If a shared literal uses
different variants, then $2u$ variant pads change membership. In addition, all $b$ data
names of its block change status. For $N^+,N^-$ every sign changes. For two distinct $D_j$
on two bits both signs change. On three bits the shared bit has opposite signs and the two
other bits each occur on just one side. No other literal of the base input uses that block.
Thus a change requires at least $b+2u=s$ names. Section~\ref{sec:proj} applies.

\paragraph{Upper bound at support $s$.}
Maintain $D_0$ for every positive literal and all choices of $N^+,N^-$ for negative
literals. There are at most four representatives per base line by Lemma~\ref{lem:base}.
Remove pads from the required input clauses by resolving against the units. To recover $D_j$
for $j\ne0$ at a pivot $x$, rotate its data block by $j$ and exchange the two $u$-element
pad sets for the positive variants $0$ and $j$. This positive permutation has support $s$.

For legality, let $P$ contain the base pivots used so far in a line's ancestry. Its premise
set can include all pins and every main clause whose positive literals outside $P$ use
variant zero. The initial representatives use $P=\varnothing$. Regularity ensures that the
next pivot $x$ is absent from the positive parent's $P$. The rotation sends every positive
occurrence of $x$ in its supporting inputs from variant $0$ to $j$. The negative variants
are invariant, and the units are permuted. The premise set after copying can include both
sets by adding $x$ to $P$. At a cut take the union of the parent sets and include the pivot.
This proves legality even when earlier dependencies must be retained. Section~\ref{sec:lift}
now supplies the refutation.

\begin{cor}[Exact variable counts]\label{cor:exact}
Let $k\ge1$, $D=15(k+1)$, $N\ge D^3$ and $n=\lfloor\sqrt{N/D}\rfloor$. There is a formula
with exactly $N$ variables on which $\lo{(k+1)}$ has a refutation of at most $18N^2$ lines
and $\ls{k}$ requires at least $2^{\lfloor n/6\rfloor}$ lines.
\end{cor}
\begin{proof}
Since $Dn^2\le N$, add fresh negative units to $A_{n,k+1}$ to reach exactly $N$ names. They
are shorter than every main clause and have empty projection. The short permutations fix the
fresh names. Thus the lower bound persists, and the short proof costs at most
\[
  260(k+1)n^3+N\le (52/3)Nn+N\le18Nn\le18N^2,
\]
since $D\le n\le N$. Also $N<D(n+1)^2\le4n^3$. Hence $2^{\lfloor n/6\rfloor}$ eventually
exceeds any fixed polynomial in $N$, uniformly over these budgets.
\end{proof}
For large $N$, all $1\le k\le\lfloor\log_2N\rfloor$ satisfy $D^3\le N$. This includes every
eventually positive sublogarithmic budget $k(N)$ without any monotonicity assumption.

\section{One more reversed sign}\label{sec:sign}
We now construct $H_{n,r}$. Use $E_2$ on all blocks of $F_n$. Each base input $B$ has at
most one positive comparison $x_{ab}$. Call that comparison variable its anchor $v$. If
there is none, use a dummy anchor. Let $j\in\{0,1\}$ be the chosen positive variant of the
anchor, with $j=0$ for a dummy.

\paragraph{Labels and guards.}
Arai and Urquhart \cite[\S4, Lemmas~3--4]{AU} distinguish clauses by padding
them to different widths. Gaevoy \cite[Theorem~33 and full version, Theorem~38]{G}
uses width together with the number of negations. At fixed width we can equivalently
count positive literals. Here and in the construction of $S_n$ we use the
\emph{difference} between two such counts to bound the number of reversals
needed to exchange the clauses.

Fix the displayed literal order within each base clause. Index both $D$ and $N$ variants by
$0,1$, taking $N^+$ first. List all pairs of a base clause and a binary vector of its
length. Put $L$ equal to the list length, so $L\le8|F_n|\le24n^3$. For a representative,
replace the variant index of the positive comparison, if present, with zero. Let $\lambda$
be the first zero-based position of the resulting pair. Thus $\lambda$ determines $B$ and
all choices except possibly $j$.

Provide $14L$ shared pads, all pinned false. For each anchor use $r$ fresh guard variables
$c_0,\ldots,c_{r-1}$. Impose $c_i\leftrightarrow c_0$ for $0<i<r$ by two binary clauses. In
the formal construction unused blocks are also allocated for the two $n$-by-$n$ arrays of
variable indices. The dummy is the unused index $z_{0,0}$ in zero-based notation. Guards for
different anchors are disjoint, and the same anchor always uses the same block.

For each data representative include two main clauses indexed by $u=0,1$. Add the first
$7(2\lambda+u)$ pads positively. Add all $r$ guards of the anchor positively if $j=u$ and
negatively otherwise. Write $G^+=\bigvee_i c_i$ and $G^-=\bigvee_i\neg c_i$. The four
possibilities for a genuine anchor, suppressing the common data context, are
\[
\begin{array}{@{}ccll@{}}
\toprule
u & \text{number of pads} & j=0 & j=1\\
\midrule
0 &14\lambda   &D_0\vee G^+ & D_1\vee G^-\\
1 &14\lambda+7 &D_0\vee G^- & D_1\vee G^+\\
\bottomrule
\end{array}
\]
The two rows have different widths. Within each row the two columns differ by exactly $r$ in
their counts of positive literals.

\paragraph{Lower bound at $r-1$ local reversals.}
A main clause has width $2|B|+7(2\lambda+u)+r$. Subtract $r$ and divide by seven, rounding
down. Since $2|B|\le6$, this recovers $2\lambda+u$. Width therefore fixes the row, the base
clause and every data choice except possibly the anchor variant. The two $D$ clauses each
contribute one positive literal. Changing $j$ changes the number of positive literals by
$r$. A signed permutation reversing at most $r-1$ names changes this count by at most $r-1$
in a non-tautological clause, regardless of how many other names move. The main clause is
fixed. Section~\ref{sec:proj} gives the lower bound.

\paragraph{The role of the two rows.}
With only the top row, setting every guard true discards the clause for $D_0$. With both
rows, either common assignment to the guards leaves a clause for each variant. Omitting the
seven extra pads in the second row would let a positive exchange of the data bits carry the
first column into the second column of the other row. The width difference prevents exactly
that exchange. The auxiliary equality clauses themselves have width two and their data
projections are empty.

\section{Global automorphisms and the support-two case}

\paragraph{Completing the upper bound for $H_{n,r}$.}
At comparison $x$ exchange its two data bits $a_0,a_1$ positively and flip all $r$ of its
guards in place. Fix everything else. The map is an involution of support $r+2$ with $r$
reversals. It exchanges $D_0,D_1$ and fixes each of $N^+,N^-$. Where $x$ is the anchor it
simultaneously exchanges $G^+,G^-$, interchanging the columns in each row of the table. The
label is unchanged. The two clauses for each guard equality are interchanged and every unit
is fixed. This proves that the move is a global automorphism.

To recover an input representative, remove the pads from its two rows with their units.
Resolve each occurrence of $c_i$ for $i>0$ with $\neg c_i\vee c_0$, and each occurrence of
$\neg c_i$ with $c_i\vee\neg c_0$. This leaves the same data clause with $c_0$ in one row
and $\neg c_0$ in the other. Resolve them. For $r=1$ the last resolution suffices once the
pads have gone.

Keep variant zero for every positive comparison and both choices on all other literals. Each
input has at most eight such representatives. A derived chain prefix has at most one
terminal positive $z$ and all other literals are positive comparisons. In a descent stage
the intermediate clauses have at most one negative comparison, with the other comparisons
positive. Thus at most two representatives are needed on any derived line. On a $z$ pivot
all four parent variants are already present for the chosen contexts. On a comparison pivot
recover the missing $D_1$ by the global involution. Section~\ref{sec:lift} then applies with
three ordinary resolutions.

\paragraph{Construction of $S_n$.}
Invert the two-bit equality representation on every comparison block and keep it unchanged
on chain blocks. Thus a positive comparison now has variants $N^+,N^-$, and a negative
comparison has $D_0,D_1$. Use the same label $\lambda$ as in Section~\ref{sec:sign}, with
one row and no guards. Add the first $7\lambda$ of $7L$ pads positively and pin them false.

Width $2|B|+7\lambda$ determines $\lambda$. The two possible positive comparison variants
contribute two and zero positive literals. Hence even a single reversal per local step, with
unlimited renamings, cannot change a main clause. Lemmas~\ref{lem:fixed}
and~\ref{lem:random} apply with the inverted blocks.

The global signed transposition
\[
  a_0\longmapsto\neg a_1,\qquad a_1\longmapsto\neg a_0
\]
exchanges $N^+$ and $N^-$ and fixes each $D_j$ as a set. No label changes because the
transformed choice is precisely the one erased when defining $\lambda$. This involution has
total support two. After removal of the pads, the same representative simulation works with
the roles of the comparison parents interchanged. This proves the last row of
Theorem~\ref{th:main}.

\paragraph{Two consequences of the global construction.}
A global copy is legal locally, and a lower bound against all local copies also holds
globally. Hence the formulas $H_{n,r}$ give adjacent separations in the reversal count
within each of the global and local systems. The special formula $S_n$ improves the total
support of the short proof when $r=2$, from four names to two.

\section{Size bounds and uniform families}\label{sec:counts}
For clarity, count base inputs by their listed occurrences, so $|F_n|\le 3n^3$ even with
redundant antisymmetry clauses. The number of base pivots is
\[
  n(n-2)+\sum_{m=2}^n m(m-1)
   = n(n-2)+(n^3-n)/3\le n^3 .
\]
The following estimates are deliberately rounded up. They include a separate allowance for
loading all input clauses before beginning the simulation.

\paragraph{Local support.}
For $A_{n,s}$ there are at most $2n^2$ base blocks, each using $b+2s+(b+2)u$ names including
pads. The number of main clauses per base input is at most $18$. Indeed, an input has at
most two positive literals, each with at most three variants, and each negative literal has
two. Thus $N\le15sn^2$ and $M\le54n^3+2n^2(2s+5u)\le60sn^3$. For initialization at most four
representatives per base clause are required, each costing at most $1+6(s+u)$ lines. Each
simulated pivot uses at most four representatives, each costing at most $b-1$ rotations and
$2b-1$ ordinary resolutions. In total this costs at most
\[
  4(1+6(s+u))\,|F_n| +28 n^3\le200sn^3
\]
before the initial load, giving the stated $260sn^3$ bound.

\paragraph{Sign budgets.}
For $H_{n,r}$ the two rows give at most $16|F_n|$ main clauses. The units number $14L$, and
there are at most $4rn^2$ binary equality clauses. The data and guard names use at most
$2n^2(2+r)$ variables. For each required representative a row costs at most $1+28L+2r$ lines
including unit and binary premises, and the last resolution costs one more. At most eight
representatives per input and two per derived clause suffice. Each derived representative
costs at most four lines, giving
\[
  \bigl(2(1+28L+2r)+1\bigr)\,8|F_n|+8n^3
\]
before the initial load. For $S_n$ there are at most $8|F_n|+7L$ inputs and $4n^2+7L$ names.
The initialization cost is at most $(1+14L)\,8|F_n|$ and the same pivot bound applies.
Substituting $L\le24n^3$ and $|F_n|\le3n^3$ and adding the respective loads gives the bounds
in Section~\ref{sec:rules}.

\paragraph{A family indexed by the exponent.}
Suppose $1\le k(N)\le\lfloor\log_2N\rfloor$ eventually. For the family index $t$ of
\cite[Definition 9]{G}, choose exactly $N=t^3$ names and set $n=t$. Eventually
$15(k(t^3)+1)\le t$, so the padding argument of Corollary~\ref{cor:exact} applies with this
choice of $n$. The short proof has at most $18t^4$ lines and the lower bound is $2^{\lfloor
t/6\rfloor}$. This argument uses only the pointwise bounds on $k$. A polynomial-time
computable budget suffices for checking the rule in polynomial time.

\section{Counting only resolution inferences}\label{sec:cuts}
A copy can transfer the result of a large derivation in a single step. How many ordinary
resolutions must the prover still perform?

\begin{thm}\label{th:cuts}
In each lower system of Theorem~\ref{th:main}, let $K$ count only the resolution inferences
in a static refutation with fixed justifications. Permit arbitrary weakening, tautologies
and any choice of complementary pivot pair. Then
\[
  K\ \ge\ \left(\frac{2b}{b+1}\right)^{\lfloor n/2\rfloor},
\]
where $b$ is as in Section~\ref{sec:local} for $A_{n,s}$, including the versions with fresh
units, and $b=2$ for $H_{n,r}$ and $S_n$. Thus the base is $3/2$ for odd $s$ and $4/3$
otherwise.
\end{thm}

\begin{proof}
First consider finite explanation trees without weakening, with a unique clash at each
resolution. Each node has a set of available input premises. At a copy by $\sigma$ one can
explain the source clause under any input set whose image is available at that node.
Different occurrences of a clause can have different explanations. Let $P$ be the set of
distinct data projections of resolution conclusions in this tree, taken at the resolutions
themselves, before any subsequent copies.

Set the auxiliaries false and choose a random restriction as in Lemma~\ref{lem:random}. A
projection is \emph{hit} if it survives this random restriction and still meets at least
$w=\lfloor n/2\rfloor$ live blocks. Suppose no member of $P$ is hit.

Call a permutation $\rho$ compatible at a node if it sends each available premise to an
input with unchanged data projection. For every such $\rho$ and conclusion $C$ we show that
$(\rho C)|_X=C|_X$ and that, if $\rho C$ survives both restrictions, its live clause cannot
be falsified by an admissible position of Lemma~\ref{lem:base}. We identify the live bits
with the base variables by the signed renaming of Lemma~\ref{lem:random}.

The input case follows from compatibility and the game property. At a copy by $\sigma$, both
$\sigma$ and $\rho\circ\sigma$ are compatible at the source, by input stability and the
premise condition. Apply induction twice. The projections agree, and the composite supplies
the assertion about falsification.

At a resolution, the induction hypothesis fixes both parent projections. The unique clash
argument of Lemma~\ref{lem:fixed} therefore fixes the projection of the conclusion. If its
live clause could be falsified, an assigned pivot would give a falsified parent by following
the false pivot literal. At a live pivot the clause meets fewer than $w$ blocks since it was
not hit. Answer the pivot query if needed, follow the falsified parent and forget extraneous
variables. Either case contradicts induction.

The empty clause survives and is falsified by the empty position. Applying the invariant at
the root with the identity permutation shows that every restriction hits $P$. Each member
has hit probability at most $((b+1)/(2b))^w$, by the block estimate of
Lemma~\ref{lem:random}. The union bound proves the claim with $|P|$ in place of $K$.

Finally normalize a fixed proof as in Lemma~\ref{lem:fixed}, choosing a single stronger
clause per non-tautological line. Inputs, weakenings and copies introduce no resolution.
Each original resolution contributes at most one new projected conclusion. Unfolding these
explanations preserves that set of projections, so $|P|\le K$.
\end{proof}

\section{Adjacent budgets for source cost}\label{sec:boundary}
A full permutation and its restriction to a source can have different costs. Consider a
three-bit block and the two clauses
\[
 D_0=a_0\vee\neg a_1,\qquad D_1=a_1\vee\neg a_2.
\]
A positive map sending $D_0$ to $D_1$ takes $a_0$ to $a_1$ and $a_1$ to $a_2$. A permutation
must move $a_2$ as well, since $a_2$ already has a preimage. Yet $a_2$ may be absent from
every premise of the copied line.

For a copy of $(\Gamma,C)$ define its \emph{source cost} by
\[
  \bigl|\{x\in\operatorname{Var}(\Gamma)\cup\operatorname{Var}(C):\pi(x)\ne x\}\bigr|.
\]
Keep the same bijections and the same premise requirements as before. Charge only this cost,
so a change to a name that occurs solely on the image side is free.

\begin{thm}\label{th:boundary}
For $n\ge3$ and $s=b+2u\ge2$ as in Section~\ref{sec:local}, $A_{n,s}$ has a refutation of at
most $260sn^3$ lines using positive local copies of source cost at most $2+u$. In
particular, $s-1$ suffices for every $s\ge3$.
\end{thm}
\begin{proof}
Use the simulation of Section~\ref{sec:local} with smaller premise sets. For each variable
$x$ outside the set of earlier base pivots on the current line's ancestry, maintain the
following properties.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\topsep}{2pt}
\item Every supporting positive occurrence of $x$ uses $D_0$. No private pad of a different
positive variant occurs in the premises, even in a unit.
\item In a three-bit block, if $a_2$ of $x$ occurs in a supporting input then $\neg x$ is
still present in the current base clause.
\end{enumerate}
At initialization use only the necessary units as premises. The canonical positive variant
uses only $a_0,a_1$. All other occurrences of $a_2$ come from negative literals. At a base
resolution the nonpivot literals survive, so taking the union preserves both properties away
from the pivot. A copy changes only the pivot block and its private pads. We can retain both
the source and image premises as the pivot joins the set of used pivots.

Regularity supplies these properties at the positive parent when $D_j$ is needed. This
parent contains no $\neg x$, so the moved names on the source side lie among $a_0,a_1$ and
the $u$ private pads for $D_0$. The rotation and pad exchange therefore cost at most $2+u$.
All inputs can still be loaded initially. The simulation has the same line bound, and
$2+u\le s-1$ for $s\ge3$.
\end{proof}

\paragraph{Completing a local action.}
Theorems~\ref{th:cuts} and~\ref{th:boundary} show that the two ways of charging for a copy can give
exponentially different proof lengths at the same budget. How much full support
suffices to simulate a copy of source cost $k$? It suffices to move the charged names
and their images.

\begin{lem}[Completion]\label{lem:completion}
Every static local copy of source cost at most $k$ can be performed by a signed
permutation of full support at most $2k$ with the same image of the clause and of
each supporting input.
\end{lem}
\begin{proof}
Let $\pi$ witness a copy of $(\Gamma,C)$, and let $p$ be its underlying permutation
of names. Write $M$ for the names in $\operatorname{Var}(\Gamma)\cup\operatorname{Var}(C)$
moved by $\pi$, including any whose only change is a sign reversal.
Keep the signed images of all names in $M$. Complete this partial action by mapping
\[
       p(M)\setminus M \quad\text{bijectively onto}\quad M\setminus p(M)
\]
with positive signs, and fix all names outside $M\cup p(M)$. Such a bijection exists
because $|p(M)|=|M|\le k$. Extend to negative literals by commutation with negation.

Every source name outside $M$ is fixed by $\pi$, so injectivity of $p$ excludes it
from $p(M)$. Thus the new permutation agrees with $\pi$ on the entire source,
and its support has size at most $|M\cup p(M)|\le2k$.
\end{proof}

\begin{cor}[Adjacent source costs]\label{cor:source}
For $n\ge3$ and $k\ge1$, the formula $A_{n,2k+1}$ has a refutation of at most
$260(2k+1)n^3$ lines using positive local copies of source cost at most $k+1$.
Every refutation using signed local copies of source cost at most $k$ requires
at least $(3/2)^{\lfloor n/2\rfloor}$ ordinary resolution steps, even with free
copies and weakening.
\end{cor}
\begin{proof}
Put $s=2k+1=3+2(k-1)$. Theorem~\ref{th:boundary} gives the upper bound with
$b=3$ and $u=k-1$, since $2+u=k+1$.

For the lower bound apply Lemma~\ref{lem:completion} independently at every copy.
If $\tau$ replaces $\pi$ at a copy of $(\Gamma,C)$, then
$\tau C=\pi C$ and $\tau\Gamma=\pi\Gamma\subseteq\Delta$. Hence the replacement
leaves the entire proof line $(\Delta,\pi C)$ unchanged. This works even for
nested copies. The refutation now has full support at most $2k=s-1$ per copy,
with exactly the original number of resolution steps. Theorem~\ref{th:cuts} with
$b=3$ gives the bound.
\end{proof}

For fixed $k$, the lower bound eventually exceeds every polynomial in the length
of the short proof. Indeed, $(3/2)^{\lfloor n/2\rfloor}\ge2^{\lfloor n/4\rfloor}$
while the upper bound is cubic in $n$.

\paragraph{Two thresholds on one formula.}
For $A_{160,3}$ the budget needed by the short proof drops from three to two
when the cost counts only source names. The same lower bound applies just below
each threshold.
\begin{center}\small
\renewcommand{\arraystretch}{1.2}\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lcc@{}}
\toprule
Bound for $A_{160,3}$ & Full support & Source cost\\
\midrule
At most $3{,}194{,}880{,}000$ lines & Budget 3 & Budget 2\\
At least $122{,}264{,}598{,}055{,}705$ resolutions & Budget 2 & Budget 1\\
\bottomrule
\end{tabular}
\end{center}
\noindent The entries follow from Theorems~\ref{th:main} and~\ref{th:cuts} and
Corollary~\ref{cor:source}, since $260\cdot3\cdot160^3=3{,}194{,}880{,}000$ and
$\lceil(3/2)^{80}\rceil=122{,}264{,}598{,}055{,}705$.

\clearpage
\section*{Formal verification}
\phantomsection\addcontentsline{toc}{section}{Formal verification}
The \link{https://github.com/kirakirag/resolution-symmetries/tree/main/lean}{formalization}
uses Lean 4.36.0 and its standard library. Run \file{lake build} in \file{lean/} and
import \file{SourceCost} for all statements. This module imports \file{Publication},
which contains the results through Theorem~\ref{th:boundary}. The
\link{https://github.com/kirakirag/resolution-symmetries}{repository} includes the
manuscript (\link{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0})
and the code (Apache 2.0).

\begin{center}\small
\renewcommand{\arraystretch}{1.2}\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}ll@{}}
\toprule
Claim & Lean declaration\\
\midrule
Adjacent full support & \file{Hierarchies.local\_support}\\
Global versus local sign budgets & \file{Hierarchies.reversal\_count}\\
Two-name signed swap & \file{Hierarchies.support\_two}\\
Exact sizes for $[15(k+1)]^3\le N$ & \file{Hierarchies.exact\_local}\\
All $1\le k\le\lfloor\log_2 N\rfloor$ & \file{Hierarchies.logarithmic\_support}\\
Family indexed by $t$ & \file{Referee.cubic\_family}\\
Resolution count for $A_{n,s}$ & \file{Histories.supportCuts}, \file{Histories.paddedCuts}\\
Resolution count for $H_{n,r}$ and $S_n$ & \file{Histories.signCuts}, \file{Histories.swapCuts}\\
Source upper bound & \file{Boundary.sourceBudget}, \file{Boundary.oneBelow}\\
Completion and simulation & \file{SourceCost.completeCopy}, \file{SourceCost.simulate}\\
Adjacent source costs & \file{SourceCost.adjacent}, \file{SourceCost.polynomialGap}\\
\bottomrule
\end{tabular}
\end{center}

The module \file{Bridge} restates the three rows of Theorem~\ref{th:main} using
chronological proofs, forward images of clauses and a separate sign bit per name.
For Lemma~\ref{lem:completion}, the formal proof constructs the completion by induction
on a list covering the moved source names. The simulation preserves the list of proof
entries and the exact resolution count.

\paragraph{Reproducing the checks.}
The script \file{reproduce.py} rebuilds the project and exports 549 named public
theorems with their dependencies. Lean and Nanoda checked all 5,023 exported
declarations. As a control, the script replaced the proof of \file{SourceCost.adjacent}
by the term \file{Nat} in a second export. Both Lean checkers and Nanoda rejected
this export. The only exported axioms are propositional extensionality, classical
choice and quotient soundness. The SHA-256 digest of \file{reports/source-sha256.txt}
for the 39 Lean modules is
\par\nobreak\smallskip\noindent{\ttfamily\footnotesize
7835b1fa3be5ad642a8f203dcd5c40e77cd05475a8b2e0470f121010a2b603a7}\par

\paragraph{Attribution.}
The Hexagon contributor, kirakirag, submits this AI-generated manuscript under the
byline \paperbyline.
The investigation began from the public problem in \cite{G} and the distinct construction in
\cite{R}. OpenAI Codex developed the mathematical arguments and generated the manuscript.
Codex and Anthropic Claude Opus 5.5 produced the original Lean formalization. Codex also
developed and formalized the source-cost separation in this revision. AI tools assisted with
literature searches and technical checks. Formal checking cannot establish priority or
settle which convention an earlier author intended.

\clearpage
\phantomsection
\end{document}